\documentclass[11pt]{article}
\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue,
  pdftitle={Pointwise optimality of the Angel--Spinka disagreement bound},
  pdfauthor={Ruiyang Chen}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\TV}{d_{\mathrm{TV}}}

\begin{document}
\begin{center}
{\Large\bfseries Pointwise optimality of the\\[3pt]
Angel--Spinka disagreement bound}\\[8pt]
{\large Ruiyang Chen}\\[4pt]
2 December 2026 \quad$\cdot$\quad Research draft
\end{center}

\begin{abstract}
Angel and Spinka proved that any finite family of probability laws admits a
joint coupling in which every pair at total variation distance $x$ disagrees
with probability at most $2x/(1+x)$. We prove that every universal disagreement
bound is at least $2x/(1+x)$ at each $x\in[0,1]$. For rational $x$, we take
uniform laws on all $k$-subsets of a ground set and compare pairs of subsets
whose intersection has exactly $k(1-x)$ elements. A Johnson graph eigenvalue
bound allows the use of Angel and Spinka's greedy assignment argument on
this fixed-intersection graph. Adding a private atom to each marginal
extends the finite construction to arbitrary real distances. This answers
Questions 17 and 18 of Angel and Spinka.
\end{abstract}

\section{Introduction}

A function $f\colon[0,1]\to[0,1]$ is a \emph{disagreement bound} if every
finite family of probability laws $(\mu_i)_{i\in I}$ on a common space has
a joint coupling $(X_i)_{i\in I}$ satisfying
\[
  \PP(X_i\ne X_j)\le f(\TV(\mu_i,\mu_j))\qquad(i,j\in I).
\]
Angel and Spinka proved that $F(x)=2x/(1+x)$ is a disagreement
bound~\cite[Theorem~2]{angelspinka}. They also established sharpness at
several sets of rational distances and showed that any disagreement
bound $f$ with $f\le F$ on an open interval must agree with $F$ throughout
that interval~\cite[Theorem~3 and Propositions~7, 11 and~12]{angelspinka}.
In Question~17 they asked whether $f(x)\ge F(x)$ at every $x$ for
every disagreement bound $f$.

Bavarian et al.\ proved worst-case sharpness for correlated sampling on
inputs at distance \emph{at most} $x$~\cite{bavarian}. Daliri, Musco and
Suresh gave an exact-distance argument at reciprocal integers
in the coupling formulation~\cite[Section~3.2]{daliri}. For an arbitrary
disagreement bound, the value at a prescribed distance gives only the
constraint for pairs at that distance.

\begin{theorem}\label{thm:pointwise}
For every $x\in[0,1]$ and every $\varepsilon>0$ there is a finite family of
laws on a finite set and a nonempty set of pairs of distinct indices, all
at total variation distance exactly $x$, such that every joint coupling
has average disagreement at least $F(x)-\varepsilon$ over those pairs.
Consequently every disagreement bound satisfies
$f(x)\ge F(x)$ for all $x\in[0,1]$.
\end{theorem}

\begin{corollary}\label{cor:min}
The pointwise minimum of two disagreement bounds is a disagreement bound.
\end{corollary}

Both bounds in Corollary~\ref{cor:min} dominate $F$ by
Theorem~\ref{thm:pointwise}. The coupling guaranteed by $F$ therefore also
satisfies their pointwise minimum. This gives an affirmative answer
to~\cite[Question~18]{angelspinka}.

\section{The fixed-intersection graph}

Let $k$ and $m$ be integers with $1\le m<k$, put $r=k-m$, and set
\begin{equation}\label{eq:parameters}
  N=\left\lfloor\frac{k^2-m}{r}\right\rfloor,\qquad
  V=\binom{[N]}{k}.
\end{equation}
Join $S,T\in V$ when $|S\cap T|=r$. The graph has positive degree because
$(k^2-m)-(k+m)r=m(m-1)\ge 0$, so $N\ge k+m$. Let $(S,T)$ be a uniformly
random oriented edge, obtained by drawing $S$ uniformly and then drawing a
uniform neighbor $T$. Let $P$ be the random walk matrix on $V$, let $\Pi$
be the projection onto constants in the uniform inner product, and put
$\lambda=\|P-\Pi\|_{2\to 2}$.

The distance-$m$ Johnson graph on the $d$-subsets of $[N]$ with $d\le N/2$
has a normalized degree-one eigenvalue $1-mN/(d(N-d))$. When
$m(N-1)\ge d(N-d)$, this eigenvalue has maximum absolute value on the
orthogonal complement of the constants~\cite[Section~3.1 and Theorem~3.10]{brouwer}.
Here take $d=k$ if $k\le N/2$. For $k>N/2$ pass to complements and take
$d=N-k$. Complementation preserves $|S\setminus T|=m$ and
$d(N-d)=k(N-k)$, and $m\le \min(k,N-k)$. The floor in
\eqref{eq:parameters} gives $m\le k^2-rN<m+r=k$. Since
\[
  m(N-1)-k(N-k)=k^2-rN-m\ge0,
\]
the eigenvalue theorem gives
\begin{equation}\label{eq:spectrum}
  \lambda=\frac{k^2-rN}{k(N-k)}<\frac{1}{N-k}.
\end{equation}

For a coloring $s$ of $V$, write $A_{\rm e}(s)$ for its probability of
agreement on a random oriented edge and $A_{\rm i}(s)$ for its probability
of agreement on two independent uniform vertices. For the color classes
$C_j$, write their probabilities as $p_j$ and set
$h_j=\mathbf 1_{C_j}-p_j$. Then
\begin{equation}\label{eq:mixing}
\begin{aligned}
  |A_{\rm e}(s)-A_{\rm i}(s)|
    &=\left|\sum_j\langle h_j,(P-\Pi)h_j\rangle\right|\\
    &\le \lambda\sum_j p_j(1-p_j)\le\lambda.
\end{aligned}
\end{equation}
In particular the error bound is uniform over partitions with any
number of classes. The upper bound on $A_{\rm e}(s)-A_{\rm i}(s)$
is also the partition modularity bound of
Koshelev~\cite[Corollary~3.1.2]{koshelev}.

\section{Agreement of selectors}

A selector is a map $s\colon V\to[N]$ such that $s(S)\in S$ for every
$S\in V$. Consider the greedy selector $s_0(S)=\min S$ in the natural
order of $[N]$.

\begin{lemma}\label{lem:greedy}
Every selector $s$ satisfies $A_{\rm i}(s)\le A_{\rm i}(s_0)$.
\end{lemma}

\begin{proof}
We give the majorization form of the greedy assignment argument
of Angel and Spinka~\cite[Lemma~15]{angelspinka}. The sum of the $j$ largest
selection probabilities of $s$ is at most the probability that a uniform
$k$-set meets the corresponding $j$ labels. That probability is
\[
  1-\frac{\binom{N-j}{k}}{\binom Nk},
\]
where the numerator is zero if $N-j<k$. The selection probabilities of
$s_0$ are nonincreasing in the label because the number of $k$-sets with
minimum $i$ is $\binom{N-i}{k-1}$. The first $j$ probabilities of $s_0$
sum to the displayed bound, since $\min S\le j$ exactly when $S$ meets
$[j]$. Thus the selection probability vector of $s_0$ majorizes that of
$s$. Applying the convex function $t\mapsto t^2$ and summing proves the
claim.
\end{proof}

On a random oriented edge, conditional on $S\cup T$, the intersection
$S\cap T$ is a uniform $r$-subset of the union by permutation symmetry.
The two greedy choices are equal precisely
when the least element belongs to the intersection. Therefore
\[
  A_{\rm e}(s_0)=\frac{r}{2k-r}.
\]
Combining \eqref{eq:mixing} with Lemma~\ref{lem:greedy} gives, for every
selector $s$,
\begin{equation}\label{eq:agreement}
  A_{\rm e}(s)
  \le A_{\rm i}(s)+\lambda
  \le A_{\rm i}(s_0)+\lambda
  \le \frac{r}{2k-r}+2\lambda.
\end{equation}

\section{From selectors to couplings}

Assign the uniform law $U_S$ on $S$ to vertex $S\in V$. Adjacent vertices
have $\TV(U_S,U_T)=1-r/k=m/k$. A joint coupling of the $U_S$ gives a
selector almost surely by taking one realization of every coupled
variable. Integrating \eqref{eq:agreement} over such a coupling shows that
the edge-average disagreement is at least
\begin{equation}\label{eq:finite}
  1-\frac{r}{2k-r}-2\lambda
  =F(m/k)-2\lambda .
\end{equation}
A shared uniform random ordering (MinHash) gives uniform marginals by choosing
the first element of each $S$, and has disagreement exactly $F(m/k)$ on
every edge. Thus \eqref{eq:finite} determines the limiting sharp value on
this sequence of graphs.

\begin{proof}[Proof of Theorem~\ref{thm:pointwise}]
Identical marginals handle $x=0$ and disjoint point masses handle $x=1$.
For $0<x<1$, first choose a rational $y\in(0,x)$ with
$F(y)>F(x)-\varepsilon/2$. Take $k$ through multiples of the denominator
of $y$ and let $m=ky$. Then $N-k=\lfloor m(k-1)/r\rfloor$ tends to
infinity. By \eqref{eq:spectrum} we can choose $k$ with
$2\lambda<\varepsilon/2$.

To raise the edge distance from $y$ to $x$, put
$a=(1-x)/(1-y)$ and set
\[
  \mu_S=aU_S+(1-a)\delta_{b_S},
\]
where the symbols $b_S$ are distinct and outside $[N]$. This uses the
private-symbol perturbation of Angel and Spinka~\cite[Proposition~9]{angelspinka}.
On each edge, the two private atoms contribute $1-a$ to the total
variation distance, giving $\TV(\mu_S,\mu_T)=ay+1-a=x$.
In any joint coupling of the $\mu_S$, replace a private symbol $b_S$
when it occurs by an independent $U_S$ sample. The new marginals are
$U_S$. On each edge, if the two original outputs agree, their common
value lies in $[N]$ and is preserved by replacement. Thus the original
coupling has edge-average disagreement at least that of the new
coupling, which is at least $F(y)-2\lambda>F(x)-\varepsilon$ by
\eqref{eq:finite}.

If $f$ is a disagreement bound, its coupling of the family just
constructed has disagreement at most $f(x)$ on each tested edge. This
gives $f(x)\ge F(x)-\varepsilon$ for every $\varepsilon>0$.
\end{proof}

\section{Relation to fixed-size correlated sampling}

Rivest's conjecture, as stated by Bavarian et al.~\cite[Section~3]{bavarian},
asked about the exact finite optimality of MinHash in a two-player model
with fixed set sizes and intersection size. Kang gave counterexamples,
including examples in which the two input sets have the same
size~\cite{kang}. Here the error $2\lambda$ in \eqref{eq:agreement} vanishes
along the chosen sequence of graphs for each rational distance. The
pointwise conclusion uses this limit.

\section*{AI disclosure}

OpenAI models directed by the contributor developed the argument, wrote
the manuscript, prepared the Lean files and checked the proof in separate
passes. The companion Lean development derives the finite-alphabet
version of Question~17 from the centered quadratic-form bound supplied
by the Johnson graph eigenvalue theorem. For Question~18 it also takes
the Angel--Spinka upper bound as an input.

\end{document}